\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={One-way NFAs require exponentially many states in two-way unambiguous simulation},pdfauthor={Ian D'Ambrosio}}

\title{One-way NFAs require exponentially many states in two-way unambiguous simulation}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{21 December 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\NFA}{\mathrm{2NFA}}
\newcommand{\Rel}{\mathcal R}
\newcommand{\Dia}{\mathcal D}
\newcommand{\Cls}{\mathcal C}
\newcommand{\Loss}{\mathcal M}
\newcommand{\sub}{\sqsubseteq}
\newcommand{\Ntwo}{\mathrm{2N}}
\newcommand{\Utwo}{\mathrm{2U}}
\newcommand{\Few}{\mathrm{2Few}}
\newcommand{\None}{\mathrm{1N}}

\begin{document}
\maketitle

\begin{abstract}
In the 2025 version of his paper on unambiguity and counters, Yamakami asks whether
$\Ntwo=\Utwo$ without an input-length ceiling. We show that $\None$ is not contained
in $\Few$, hence $\Ntwo\ne\Utwo$. Our witness is an explicit binary language family
with $6(h+1)$-state one-way NFAs. Each equivalent two-way NFA either has exponentially
many states in $h$ or has at least $2^k$ distinct accepting runs on $w^k$ for every
$k\ge1$, for one fixed nonempty word $w$. The two-slot lemma tests one relation
entry at either of two positions. It encodes independent choices as distinct
accepting runs on one common input, even when the head reverses direction.
Without such a burst, the segment diagrams reverse relation inclusion.
OpenAI's order-reversing image method then gives the state bound.
We prove the full dichotomy about ordinary runs in Lean~4.
\end{abstract}

\section{Statement and machine model}

A one-way nondeterministic finite automaton (1NFA) reads one symbol per move.
It accepts when some state path from the initial state ends in a final state after the last symbol.
Section~\ref{sec:binary} defines the binary 1NFA for $L_h$ on every input, not just on code words.

A two-way nondeterministic finite automaton ($\NFA$) has a finite state set,
one initial state, a set of final states, and a transition relation.
A transition reads the symbol at the current head position, changes state, and moves by $-1$, $0$, or $1$.
The two endmarkers occupy positions $0$ and $n+1$ on a word of length~$n$.
The head starts at position $0$ and cannot leave the marked tape.
A configuration is a state and a head position.
An accepting run is a finite configuration list from the initial configuration.
Each consecutive pair follows a legal transition. The last state is final and no earlier state is final.
A list with one configuration can accept. Missing transitions and infinite branches do not give extra accepting runs.

The corresponding Lean types are:
\begin{center}
\begin{tabular}{ll}
Machine & \texttt{Challenge.TwoNFA}\\
Configuration & \texttt{Challenge.Config}\\
Accepting run & \texttt{Challenge.TwoNFA.Run}
\end{tabular}
\end{center}
The run type counts configuration lists, not transition names or proofs of legality.
The start check is \texttt{TwoNFA.accepting}. The move and first-final checks are in
\texttt{TwoNFA.endsInFinal}.
The input has no length ceiling. We do not impose a time bound on the target machines.

\begin{theorem}[Periodic ambiguity dichotomy]\label{thm:main}
Let $h\ge2$. The language $L_h$ is binary and has an ordinary 1NFA with $6(h+1)$ states.
For any $s$-state $\NFA$ recognizing $L_h$ on all binary words, at least one of the following holds:
\begin{enumerate}
\item $2(s+1)\ge D(h)$, where
\[
 D(h)=\max\left\{2^{\lfloor(h-2)/127\rfloor}, (81/80)^{h-200}\right\}.
\]
\item There is a nonempty binary word $w$ such that for every $k\ge1$ there are
at least $2^k$ distinct accepting runs on $w^k$.
\end{enumerate}
\end{theorem}

In a nonuniform family, the machine can depend on $h$, but its state count is polynomial in $h$.
The classes $\None$ and $\Ntwo$ allow one-way and two-way nondeterministic motion, respectively.
The class $\Utwo$ allows at most one accepting run per input, and $\Few$ allows a polynomial in $(h,n)$.
All these conditions hold on every word for a total language.

\begin{corollary}\label{cor:class}
$\None\not\subseteq\Few$ and $\Ntwo\ne\Utwo$.
In the worst case, simulating a binary $r$-state 1NFA by a two-way unambiguous automaton
requires $2^{\Theta(r)}$ states. The same order holds for targets with subexponential
ambiguity as a function of input length.
\end{corollary}
\begin{proof}
The family $(L_h)$ lies in $\None$. A one-way scanner with endmarkers also puts it in $\Ntwo$.
For a polynomial-state simulator, choose $h$ large enough that $2(s+1)<D(h)$, then fix that machine.
On inputs of length $n=k|w|$ the burst gives at least $2^{n/|w|}$ runs.
This exceeds every polynomial in $(h,n)$ at the fixed $h$, and every bound $2^{o(n)}$.
Thus the family is outside $\Few$, which contains $\Utwo$.
For the state lower bound at all large $r$, take $h=\lfloor r/6\rfloor-1$
and add unreachable states to reach $r$ if needed.
For the upper bound, a one-way deterministic scanner stores the subset of reachable source states.
There are at most $2^r$ subsets, and endmarkers require only constant state overhead.
\end{proof}

\paragraph{Conventions and scope.}
Yamakami's question concerns unrestricted length, not a promise with a polynomial ceiling.
For polynomial ceilings, Yamakami proved $\Ntwo/\mathrm{poly}=\Few/\mathrm{poly}=\Utwo/\mathrm{poly}$
\cite[Theorem~4.2]{few}. The unrestricted equality appears in \cite[Section~7, Question~3]{counters}.
The result leaves open the corresponding questions for fixed exponential input ceilings,
pushdown automata, and counter automata. It does not settle whether uniform $\mathrm{NL}$ equals $\mathrm{UL}$.
Yamakami's November 2026 follow-up studies the effect of ceilings, size, and time bounds~\cite{ceilings}.

Yamakami's left-marker convention in \cite[Sections~2.2--2.3]{few} counts paths to halting final states.
Such paths are first-final lists. Treat rejecting halts as nonfinal states with no moves.
Return-to-start and termination requirements only restrict the target machines.
The lower bound also applies to the no-stay subclass, without simulating stationary moves.
Section~2.1 of~\cite{counters} gives conflicting descriptions of whether $\varepsilon$-moves are allowed.
A move that does not read the symbol is represented by the same move enabled on every scanned symbol.
The same configuration lists are legal. Prohibiting these moves only restricts the target class.
If a convention starts on the first input cell, prepend one deterministic entry move from the left marker.
This preserves accepting lists up to the common prefix and adds one state.
If identical transitions carry separate names, erasing the names preserves the language and cannot increase the count.

To implement the source with endmarkers and explicit halting states, add an entry state and two halting states.
The entry state moves right from the left marker. At the right marker, move left into the appropriate halting state.
If an ordinary transition is missing, move right into the rejecting state instead.
This uses at most $6(h+1)+3$ states and no stays. All branches halt in linear time.
For a return-to-start rule, replace the halts by deterministic left sweeps that remember the outcome.
At the left marker, each sweep enters its halting state by a stay.
If stays are forbidden as well, use one right move and one left move to enter the halting state at the left marker.
These stricter source conventions cost only a constant number of states.

\paragraph{Prior results and the proof.}
Sakoda and Sipser~\cite{ss} introduced the deterministic simulation problem.
Geffert and Pighizzini~\cite{gp} obtained polynomial-size unambiguous simulation on unary inputs.
Leung~\cite[Theorem~1]{leung} gives an exponential bound for polynomially ambiguous \emph{one-way} simulators.
Adeogun and Kapoutsis~\cite{ak} give a quadratic bound for deterministic two-way simulation of one-way liveness.
Katayama~\cite[Section~19]{katayama} studies unary simulation with one deterministic return and a one-way deterministic target.
Kriebel~\cite{kriebel} treats binary determinization and complementation with a cubic-size one-way source.
TheoremDB record R816~\cite{r816} reports a binary deterministic lower bound with a linear-size source.
Thus a linear binary source is not by itself the new ingredient.

The new step is Lemma~\ref{lem:switch}. OpenAI obtains order reversal by recognizing the complement~\cite{comp}.
Its deterministic bound~\cite{det} uses the structure of deterministic runs, which general unambiguous machines lack.
For positive recognition, allowing more segment edges preserves a test of a present entry, not an absent one.
The two-slot test instead makes each independent choice recoverable from an accepting run on the same repeated word.
It forces order reversal for small-ambiguity positive recognition, without determinism or complementation.

We use OpenAI's path diagrams and order-reversing image argument~\cite[Theorem~2.1 and Sections~2--4]{comp}.
Section~\ref{sec:binary} encodes relation products with a binary 1NFA.
Section~\ref{sec:interval} describes the visits that the diagrams record.
Lemmas~\ref{lem:loss}--\ref{lem:chain} bound the losses along a diagram chain.
Theorem~\ref{thm:bound} uses this bound and an ordered restriction of relation entries to conclude the proof.

\section{The binary source}\label{sec:binary}

Write $\Rel_X$ for the monoid of relations on a finite set $X$.
Multiplication follows the order of reading, so $x(PQ)z$ means $xPy$ and $yQz$ for some $y$.
Write $I_Y$ for the identity relation on $Y$ and $P^*$ for reflexive transitive closure.

Let $q=h+1$. Number the elements of $X$ by residues modulo $q$, and put $z=0$ and $H=X\setminus\{z\}$.
The source uses two registers $A_i,B_i$ for $i\in X$. Only $A_0$ is initial and final.
On an auxiliary alphabet use these four operations:
\[
\begin{array}{c|c|l}
 & \text{code} & \text{transition relation}\\ \hline
 a & 00 & A_i\mapsto A_{i+1},\quad B_i\mapsto B_i\\
 b & 01 & A_i\mapsto A_i,\quad B_i\mapsto B_{i+1}\\
 c & 10 & \text{identity plus } A_0\to B_0\\
 d & 11 & \text{only } B_i\to A_i
\end{array}
\]
Keep the register and the first bit of any incomplete pair in the state.
On the second bit, apply the operation and clear the first-bit memory.
The three values of this memory give $6q$ states. Only $A_0$ with clear memory accepts.
This defines $L_h$ on all binary words, including the empty word and the rejected odd-length words.
It is \texttt{Challenge.family}, defined by \texttt{Challenge.source} in Lean.

For a relation $R\in\Rel_X$, take its pairs in lexicographic order and use
\[
 a^{[-i]_q} b^{[-j]_q}\,c\,a^i b^j\qquad\text{for each }(i,j)\in R,
\]
where brackets denote the least nonnegative residue. Append $d$ once after all the pairs.
The rotations commute because they act on distinct registers.
Each displayed word acts as the identity with the extra edge $A_i\to B_j$.
These extra edges cannot compose with one another, so concatenation takes their union.
The final $d$ removes paths that never switched and returns all surviving paths to register $A$.
Thus the binary code $C(R)$ realizes exactly $R$ between $A$ states, and it is nonempty even for $R=\varnothing$.
In particular, for $R_1,\ldots,R_l\in\Rel_X$,
\begin{equation}\label{eq:code}
 C(R_1)\cdots C(R_l)\in L_h\quad\Longleftrightarrow\quad z(R_1\cdots R_l)z.
\end{equation}

\section{Diagrams and accepting runs}\label{sec:interval}

A diagram has $m$ labels of sign $+$ and $m$ of sign $-$.
The signs indicate the direction of travel. A diagram records four relations:
\[
\begin{array}{c|cc}
 & \text{exit right }(+) & \text{exit left }(-)\\ \hline
 \text{enter from left }(+) & F & L\\
 \text{enter from right }(-) & R & B
\end{array}
\]
Here $F$ and $B$ are forward and backward through relations. The relations $L$ and $R$ are returns.
Place factors in order. An exit at an internal cut becomes an entry at the adjacent factor with the same directed label.
A product edge means that a finite path of visits starts at the outer entry and ends at its first outer exit.
A visit to consecutive factors compresses to a product edge. Conversely, a witness for that edge expands to those visits.
This proves associativity. The empty product has identity through relations and no returns.
Write $\Dia_m$ for this finite monoid and $a\sub b$ for componentwise inclusion.
In particular,
\[
 F_{ab}=F_a(L_bR_a)^*F_b,\qquad B_{ab}=B_b(R_aL_b)^*B_a,
 \qquad L_a\subseteq L_{ab},\quad R_b\subseteq R_{ab}.
\]
Reflection reverses factor order and exchanges the signs, $F$ with $B$, and $L$ with $R$.

For a given $s$-state target, use $m=s+1$ states by adding a success state.
Use one copy of these states as labels of each sign.
Replace all outgoing moves from a final state by a single stay into success.
In success, the head moves right until it exits the right marker.
No move in the original states can leave the marked tape.
Truncation at the first final configuration and this forced suffix give inverse maps
between ordinary accepting runs and augmented paths that exit in success.
This includes a run that accepts before making any move.

A cell diagram records finite strings of stays followed by one move out of the cell.
The exit label uses the destination state of this last move.
The original initial state enters the left marker from the left with a positive label.
The markers have fixed diagrams, and the ordinary cells give a monoid map
$\tau:\{0,1\}^*\to\Dia_m$.

\paragraph{Realization and readout.}
A visit starts at entry and ends at first exit. A trace keeps only the directed edges
of visits to designated slots, in order, and gives each token its slot address.
For nonempty slots, the configuration list determines the crossings of the two cuts around each slot.
A stay does not cross a cut. An empty slot has two ordered cuts at the same tape position.
Crossing it gives one identity through edge and no return. Cross its cuts in the reverse order in a leftward crossing.
If several cuts coincide, use their tape order in the direction of travel.
The cut events use no machine steps.

A fitted trace has a witness path in the product of the cell and slot diagrams.
Replace each edge in that witness by a finite visit with the same entry, exit, and direction.
This substitution works even for repeated visits and for returns.
At every join the current exit determines the next entry, and the two labels agree.
Starting at the left marker and ending at the right exit therefore gives a physical augmented path.
Its addressed cut events recover the specified trace, including empty slots.
Two traces cannot give the same augmented configuration list, because the list fixes these events.
Nor can they give the same ordinary first-final list, because the deleted success suffix is unique.
Thus distinct fitted traces give distinct ordinary accepting runs.

The Lean proof composes visits with \texttt{Replay.Chain.visit}.
It proves unique cut readout with \texttt{Replay.Exec.unique\_of\_trajectory}.
The lemma \texttt{TraceReplay.fits\_injects} gives the injection into augmented lists on the exact input.
The lemma \texttt{FirstFinal.fullRun\_injects} injects those lists into standard runs.
The acceptance equivalence is \texttt{Model.accepts\_iff}.

\section{Two slots for one relation entry}\label{sec:test}

For $U\in\Rel_H$ put $\widehat U=U\cup\{(z,z)\}$.
A segment is a concatenation of codes of hatted relations, including the empty concatenation.
Denote its binary word by $u$ and its product of relations on $H$ by $U$.
The relation product of its codes on $X$ is $\widehat U$. Keep the chosen factorization for now.

\begin{lemma}[Two slots]\label{lem:switch}
If two segments satisfy $\tau(u)\sub\tau(v)$ and $V\not\subseteq U$, then the target
has a periodic burst as in Theorem~\ref{thm:main}.
\end{lemma}
\begin{proof}
Choose $(x,y)\in V\setminus U$. The separator relations on $X$ are
\[
 A=\{(z,x),(z,z)\},\quad T=\{(y,z),(z,x)\},\quad E=\{(y,z),(z,z)\}.
\]
For $P,Q\in\Rel_H$, the relation $A\widehat P T\widehat Q E$ is supported on $(z,z)$.
The first move from $z$ either tries $xPy$ before $T$ or waits at $z$ to try $xQy$ after $T$.
Therefore the product equals $I_{\{z\}}$ if $xPy$ or $xQy$ holds, and is empty otherwise.
This also holds for $x=y$.
Write $W(p,q)=C(A)pC(T)qC(E)$ for a block with slots $p,q$.

For example, let $H=\{1,2\}$, $x=1$, $y=2$, $U=\varnothing$, and $V=\{(1,2)\}$.
In $W(v,u)$ the relation path through the five factors is $z,1,2,z,z,z$.
In $W(u,v)$ it is $z,z,z,1,2,z$. With both slots equal to $u$ neither path is possible.
The example illustrates the relation test. The diagram inclusion in the lemma is an additional hypothesis on the target.

For each binary choice pattern of length $k$, concatenate $k$ blocks, choosing $W(v,u)$ or $W(u,v)$ in each block.
Equation~\eqref{eq:code} gives acceptance. Replacing a whole block by $W(u,u)$ forces rejection.
Fix an accepting path for each pattern. Its visits to the $v$ slot of each block must use an edge outside $\tau(u)$.
Otherwise the same visits can be realized on $W(u,u)$ in that block, which would give an accepting path on a rejected input.
All visits to the other slot use edges in $\tau(u)$.

Now replace every $u$ slot by $v$. Diagram inclusion permits the same trace on the common word $W(v,v)^k$.
Compare the traces only on this common tape, with its slot boundaries and addresses fixed.
The boundaries on the earlier tapes need not agree with these boundaries.
For each block the unique slot with an edge outside $\tau(u)$ recovers the original choice.
The readout in Section~\ref{sec:interval} gives distinct ordinary accepting runs for all patterns.
The separators have nonempty codes, so $w=W(v,v)$ is nonempty and does not depend on $k$.
\end{proof}

If there is no burst, the segment diagrams form a submonoid $S_0$ of $\Dia_m$ with a surjective homomorphism
\begin{equation}\label{eq:anti}
 \phi_0:S_0\longrightarrow\Rel_H,\qquad
 \phi_0(\tau(u))=U,\qquad
 a\sub b\ \Longrightarrow\ \phi_0(b)\subseteq\phi_0(a).
\end{equation}
Lemma~\ref{lem:switch} gives order reversal. Apply it in both directions for well-definedness.
Concatenation gives multiplication, and a single hatted code gives each relation in the image.
We next bound the size of any diagram monoid with such an image.

\section{Recurrent classes and loss}\label{sec:classes}

We work in $\Dia_m$. For an idempotent $e$ and $a$ in its corner $e\Dia_m e$, so that $ea=ae=a$, put
\[
 K_e=(L_eR_e)^*,\qquad P_e=K_eF_eK_e,\qquad U_e(a)=K_eF_aK_e.
\]
These formulas treat the positive direction. For the negative direction apply the same definitions after reflection.
Idempotence gives $F_eK_eF_e=F_e$, so $P_e^2=P_e$.
Call a label $p$ recurrent if $pP_ep$. Mutual $P_e$-reachability is an equivalence relation on recurrent labels.
Write $\Cls_e$ for the classes of both signs, kept separate. There are at most $2m$ classes.

Since $ea=ae=a$, the product formulas give
\[
 L_e\subseteq L_a,\quad R_e\subseteq R_a,\quad
 F_eK_eF_a\subseteq F_a,\quad F_aK_eF_e\subseteq F_a.
\]
Hence $P_eU_e(a)$ and $U_e(a)P_e$ are subrelations of $U_e(a)$.
The property $pU_e(a)p$ is therefore constant on each class.
Write $\Loss_e(a)$ for the set of classes where this property fails, called the loss of $a$ relative to $e$.

\begin{lemma}\label{lem:loss}
For $a,b$ in the corner of $e$,
\[
 \Loss_e(e)=\varnothing,\qquad \Loss_e(ab)\subseteq\Loss_e(a)\cup\Loss_e(b).
\]
The union of one rectangle per positive class covers $F_e$.
If a class is outside $\Loss_e(a)$, its rectangle lies in $F_a$.
The same claims hold for the backward relation. In particular, empty loss implies $e\sub a$.
\end{lemma}
\begin{proof}
We have $U_e(e)=P_e$. Also $(L_bR_a)^*$ contains $K_e$, so $U_e(ab)$ contains $U_e(a)U_e(b)$.
If both factors have a loop at a representative, the product has a loop there too.
Reflection reverses the factors but gives the same loss inclusion.

For a recurrent $p$, take the rectangle
\[
 \{x:x(F_eK_e)p\}\times\{y:p(K_eF_e)y\}.
\]
It lies in $F_e$ by idempotence. The identities
$F_eK_eP_e=F_eK_e$ and $P_eK_eF_e=K_eF_e$ make it independent of the representative.
For coverage use $F_e=F_eP_e^mF_e$. This follows from $F_eK_eF_e=F_e$ and $K_e^2=K_e$.
A witness on the right visits $m+1$ labels on its $P_e$ part, so one label $p$ repeats.
Transitivity gives $pP_ep$. The parts before and after $p$ belong to $F_eK_e$ and $K_eF_e$,
by the absorption identities and the reflexivity of $K_e$.
If $pU_e(a)p$, insert that loop between the two rectangle factors.
The resulting edge lies in $F_eK_eF_aK_eF_e\subseteq F_a$.
Reflect to obtain the claim for $B_e$. The corner equations preserve returns.
\end{proof}

\begin{lemma}[Changing the context]\label{lem:context}
Suppose $e,d$ are idempotent and $ued_0=d$. For any fixed $J\subseteq\Cls_e$,
there is a fixed $J'\subseteq\Cls_d$ of size at most $2|J|$ such that
\[
 a\in e\Dia_me,\quad uad_0\in d\Dia_md,\quad \Loss_e(a)\subseteq J
 \quad\Longrightarrow\quad \Loss_d(uad_0)\subseteq J'.
\]
Here $J'$ depends on the context $u,d_0$ and on $J$, not on $a$.
\end{lemma}
\begin{proof}
For each positive class of $d$, choose a representative $x$ and a witness for $x(K_dF_dK_d)x$.
Expand the $F_d$ edge through $u,e,d_0$. For negative classes use the reflected construction.
Label each through traversal of $e$ by one covering class from Lemma~\ref{lem:loss}.
If no traversal on the witness has a label in $J$, Lemma~\ref{lem:loss} preserves every through traversal in $a$.
The returns also survive because $ea=ae=a$ gives $L_e\subseteq L_a$ and $R_e\subseteq R_a$.
Take $J'$ to consist of the classes with at least one traversal labeled by $J$.

Two different positive classes of $d$ cannot use the same covering class of $e$.
Their paths would use edges of the same rectangle at the same directed cuts.
Cross those edges within the rectangle and swap the suffixes in the context.
The new paths give $xP_dy$ and $yP_dx$ for the two representatives, a contradiction.
The reflected argument applies to two negative classes of $d$.
Thus at most two classes of $d$ can use each label in $J$.
\end{proof}

\section{A bound for a chain of idempotents}

For idempotents write $d\le e$ if $ed=de=d$.
This is a partial order by associativity and is distinct from diagram inclusion.

\begin{lemma}[Absorption]\label{lem:absorb}
If $d\le e$, then $K_e\subseteq K_d$.
Multiplying $P_d$ on either side by $F_e$ or by $P_e$ gives a subrelation of $P_d$.
\end{lemma}
\begin{proof}
The returns of $e$ occur in $d$, so $K_e\subseteq K_d$.
Use three consecutive factors $d,e,d$. Write $c_1,c_2$ for the two internal cuts, from left to right.
Starting at $c_1$ and moving right, realize $F_eK_dF_d$ as follows.
Cross $e$. For the $K_d$ part at $c_2$, use left returns of the last $d$ and right returns of $de=d$.
Then cross the last $d$. Group the final two factors as $ed=d$.
The path alternates returns at $c_1$ until crossing that right block, giving $F_eK_dF_d\subseteq K_dF_d$.

For $F_dK_dF_e$, start at the left outside entry and cross the first $d$.
At $c_1$ the $K_d$ part uses left returns of $ed=d$ and right returns of the first $d$.
Cross $e$ and end at $c_2$. Group the first two factors as $de=d$.
The first arrival at $c_2$ is a through traversal of this grouped block.
All remaining visits give alternating returns at $c_2$, so $F_dK_dF_e\subseteq F_dK_d$.
The two inclusions give absorption by $F_e$. Since $K_dP_d=P_dK_d=P_d$ and $K_e\subseteq K_d$,
they also give absorption by $P_e=K_eF_eK_e$.
\end{proof}

\begin{lemma}\label{lem:classes}
If $d\le e$, each class of $d$ contains a full class of $e$ outside $\Loss_e(d)$,
or contains at least two full classes of $e$.
\end{lemma}
\begin{proof}
For a positive recurrent $x$ of $d$, write $S=(L_dR_e)^*$ and $T=(L_eR_d)^*$.
The equations $ed=de=d$ give $F_d=F_eSF_dTF_e$.
Substitute this in $x(K_dF_dK_d)x$ and split the outer two $F_e$ edges across covering rectangles.
The resulting path has the form
\[
 x\ \underbrace{K_dF_eK_e}_{A}\ p\
 \underbrace{K_eF_eSF_dTF_eK_e}_{U_e(d)}\ q\
 \underbrace{K_eF_eK_d}_{C}\ x,
\]
where $p,q$ are recurrent for $e$. The middle relation lies in $P_d$ because $K_e\subseteq K_d$.
By Lemma~\ref{lem:absorb}, $P_d$ absorbs $A$ and $C$ on either side.
Thus $xP_dp$ follows from $xP_dxAp$, and $pP_dx$ follows from $pP_dqCx$.
Also $xP_dq$ follows from $xApP_dq$, and $qP_dx$ from $qCxP_dx$.
Absorption by $P_e$ puts the full $e$-classes of $p,q$ inside the $d$-class of $x$.
If these are the same old class, $pU_e(d)qP_ep$ gives $pU_e(d)p$, so the class survives.
Otherwise there are two full old classes. Reflection treats the negative direction.
\end{proof}

\begin{lemma}[Total loss]\label{lem:chain}
Suppose $b_l\le\cdots\le b_0$ and $J\subseteq\Cls_{b_0}$, with $\Loss_{b_0}(b_i)\subseteq J$ for all $i$.
Then
\[
 \sum_{i=1}^{l}|\Loss_{b_{i-1}}(b_i)|\le 2|J|.
\]
\end{lemma}
\begin{proof}
Select one label from each $b_0$-class outside $J$.
Every selected label remains recurrent by $K_{b_0}\subseteq K_{b_i}$ and the surviving loop.
No class lost at step $i$ contains a selected label. The inclusion $K_{b_0}\subseteq K_{b_{i-1}}$
preserves that loop in $U_{b_{i-1}}(b_i)$.

Let $n_i$ count the $b_i$-classes with no selected label.
Give each such old class two tokens if it survives the step and one token if it is lost.
By Lemma~\ref{lem:classes}, every class counted at time $i$ contains old classes with at least two tokens in total.
The old classes used in this count do not overlap between new classes.
Thus $2n_i\le 2n_{i-1}-|\Loss_{b_{i-1}}(b_i)|$.
Sum these inequalities and use $n_0=|J\cap\Cls_{b_0}|\le |J|$.
\end{proof}

\section{The order-reversing image bound}\label{sec:amplify}

\begin{theorem}\label{thm:bound}
Let $|H|=h\ge2$. A surjective homomorphism from a subsemigroup of $\Dia_m$ to
$\Rel_H$ that reverses inclusion implies $2m\ge D(h)$.
\end{theorem}
\begin{proof}
We first record two facts about corners.
If a finite semigroup $S$ maps onto a monoid $M$ by $\phi$ and $Q$ is idempotent in $M$,
take a minimal idempotent $d$ with $\phi(d)=Q$ for the order $\le$.
Every element of a finite semigroup has an idempotent positive power.
Indeed, its powers eventually repeat with a period, and an exponent past that point divisible by the period suffices.
Thus such a lift exists. The corner $dSd$ maps onto $QMQ$ by sandwiching preimages with $d$.
An element of this corner mapping to a unit has an idempotent power mapping to $Q$.
That power equals $d$ by minimality, so the element is itself a unit in the corner.

Next, let $P\in\Rel_H$ be idempotent, let $F\subseteq H$, and set $I=I_F$.
If $IPI=I$, then $Q=PIP$ is idempotent with $Q\le P$.
The corner $Q\Rel_HQ$ is isomorphic to $\Rel_F$ by $Z\mapsto IZI$.
Indeed $Z=QZQ=PIZIP$ since $PZ=ZP=Z$.
The inverse sends $A=IAI$ to $PAP=QAQ$, and $(PAP)(PBP)=PABP$ since $IPI=I$.
Restriction preserves inclusion.

Use the first fact to replace the starting semigroup by the corner of a minimal idempotent lift of $I_H$.
Thus take a submonoid $S$ of a diagram corner with identity $e$ and
an order-reversing unital map $\phi:S\to\Rel_H$ onto $\Rel_H$.
Every permutation has a unit lift in $S$.

\paragraph{Induction claim.}
For any such data, if $a\in S$ maps to $I_H\cup\{(x,y)\}$ with $x\ne y$, then $c=|\Loss_e(a)|\ge D(h)$.
We have $c\ge1$, since $c=0$ would imply $e\sub a$ and hence $\phi(a)\subseteq I_H$.
This gives the claim for $h=2$. Assume the claim for all smaller sizes at least two.

Choose an integer $t$ with $2t+1\le h$, disjoint lists $u_1,\ldots,u_t$ and $v_1,\ldots,v_t$ of distinct points,
and another point $o$. Conjugate $a$ by unit lifts of permutations to form $s_i$ and $s'_j$ with images
$I_H$ enlarged by $(u_i,o)$ and by $(o,v_j)$, respectively.
For each conjugation the two context factors multiply to $e$.
Lemma~\ref{lem:context} gives loss at most $2c$ for each conjugate.
The union of all these losses has size at most $4tc$.
It contains the loss of every product $s_is'_j$ by Lemma~\ref{lem:loss}.

Put $P_0=I_{H\setminus\{o\}}$, and choose an idempotent lift $b_0$ by powering. Then
\[
 g_{ij}=b_0s_i s'_j b_0,\qquad \phi(g_{ij})=P_0\cup\{(u_i,v_j)\}.
\]
The product can use $o$ as an intermediate point before the endpoint restriction by $P_0$.
Since $b_0eb_0=b_0$, Lemma~\ref{lem:context} gives one set of at most $8tc$ classes of $b_0$ covering all these losses.

\paragraph{Ordered insertion.}
Insert pairs in lexicographic order of $(i,j)$, with $i$ first.
Let $P_l$ be $P_0$ with the first $l$ pairs added.
Multiplication of such enlarged partial identities takes the union because no $v_j$ is a $u_i$.
At step $l$ for pair $(u_i,v_j)$, take $b_l$ to be an idempotent power of $b_{l-1}g_{ij}b_{l-1}$.
Then $b_l\le b_{l-1}$ and $\phi(b_l)=P_l$.
All losses relative to $b_0$ stay within the same set of $8tc$ classes by Lemma~\ref{lem:loss}.
Write $\delta_{ij}=|\Loss_{b_{l-1}}(b_l)|$. Lemma~\ref{lem:chain} gives
\begin{equation}\label{eq:cost}
 \sum_{i,j=1}^t\delta_{ij}\le16tc.
\end{equation}

\paragraph{The smaller instance.}
At this step put $b=b_{l-1}$ and $P=P_{l-1}$.
Remove $o$, the $u$'s with index less than $i$, and the $v$'s with index less than $j$.
Call the remaining set $F$. Each earlier pair has a smaller row or, in row $i$, a smaller column.
Hence
\[
 |F|=h-i-j+1,\qquad I_F P I_F=I_F,\qquad
 I_F P_l I_F=I_F\cup\{(u_i,v_j)\}.
\]
This order retains more points than the uniform restriction in~\cite{comp}.
The size $|F|$ is at least two by $2t+1\le h$, and is less than $h$.

Within $bSb$ take a minimal idempotent lift $d$ of $Q=PI_FP$.
The two corner facts show that $dSd=d(bSb)d$ maps onto $\Rel_F$ by $a'\mapsto I_F\phi(a')I_F$,
with order reversal and unit lifts. Here $Q(P\Rel_HP)Q=Q\Rel_HQ$ since $Q\le P$.
In the smaller problem $db_ld$ maps to $I_F\cup\{(u_i,v_j)\}$, since $PP_lP=P_l$ and $I_FPI_F=I_F$.
As $dbd=d$, Lemma~\ref{lem:context} bounds the loss of $db_ld$ relative to $d$ by $2\delta_{ij}$.
Induction bounds this loss below by $D(h-i-j+1)$. With \eqref{eq:cost} this gives
\begin{equation}\label{eq:rec}
 c\ge\frac1{32t}\sum_{i,j=1}^t D(h-i-j+1).
\end{equation}

\paragraph{The two estimates.}
For $h\ge129$, use $t=64$. Each summand in \eqref{eq:rec} is at least $D(h-127)$, and
$c\ge2D(h-127)\ge2^{\lfloor(h-2)/127\rfloor}$. Below $129$ use $c\ge1$.
For the second bound put $\lambda=81/80$. When $h\le200$, $c\ge1$ suffices.
Otherwise use $t=100$. Keeping the $\lambda$ term from each summand, the coefficient of $\lambda^{h-200}$ is
\[
 \frac{1}{3200}\sum_{i,j=1}^{100}\lambda^{1-i-j}
 =\frac{\lambda(1-\lambda^{-100})^2}{3200(\lambda-1)^2}>1.
\]
The equality is the product of two geometric sums. For the inequality use
$100\cdot80^{100}<29\cdot81^{100}$ and $6480(71/100)^2>3200$.
This closes both parts of the induction. Surjectivity gives an $a$ as in the induction claim,
and $c\le|\Cls_e|\le2m$.
\end{proof}

To finish Theorem~\ref{thm:main}, suppose the burst fails. Equation~\eqref{eq:anti}
gives the image map for Theorem~\ref{thm:bound} with $m=s+1$. Thus $2(s+1)\ge D(h)$.

\section{Witness length and formal verification}

When $2(s+1)<D(h)$, there must be two segments that violate order reversal.
A segment determines a pair consisting of its diagram and its relation on $H$.
There are at most $M=2^{4(s+1)^2+h^2}$ such pairs. A shortest representative of a pair uses at most $M$ hatted blocks.
If two prefixes have equal pairs, delete the intervening blocks. Multiplication preserves both coordinates of the resulting pair.
The shortest representative can be empty, and both witnesses can be replaced by shortest representatives.
A relation code has at most $C_{\max}=2(q^2(2q+1)+1)$ bits, since each opposite rotation pair uses at most $q$ copies of its letter.
The three separator codes then give $|w|\le(2M+3)C_{\max}$.
This estimate is separate from the Lean theorem. We do not use it to claim a result for bounded input lengths.

\paragraph{Lean checks.}
\texttt{Challenge.frozen} states the result in a module that imports only \texttt{Init}.
\texttt{Solution.answer} proves that proposition, including the exact source count, the two state bounds,
the injection into first-final runs, and the class conclusions.
The proof does not stop at fitted traces. It first realizes them on the marked tape and then injects them into
ordinary accepting lists by \texttt{FirstFinal.fitted\_standard\_runs}.
\texttt{Challenge.Large} clears the denominator of the rational bound and truncates $h-200$ at zero.
For $h<200$ the second bound is automatic in either form.
\texttt{Challenge.Burst} states an injection from $k$-bit strings into the ordinary run type on $w^k$.
\texttt{Classes.one\_not\_subset\_few} and \texttt{Classes.twoN\_ne\_twoU} prove the class separations.

The pinned build uses Lean~4.34.1. The replay bundle records the exact Mathlib revision and the dependency lockfile.
From its \texttt{proof/} directory, run \texttt{lake build} and \texttt{lake env lean FrozenCheck.lean}.
The latter checks the exact theorem type and reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The proof chain uses neither \texttt{sorry} nor \texttt{native\_decide}.
The companion Python verifier uses only the standard library. It checks file hashes and finite controls,
including empty slots, reverse visits, and the forced success suffix. These finite checks do not replace the proof.

\paragraph{Credit and research-system disclosure.}
The Lean source reuses OpenAI's diagram and corner library for \texttt{TwoWayComplementation}~\cite{comp}.
The upstream code is licensed under Apache~2.0.
The replay bundle keeps its credit and license text. The two-slot argument and its trace-to-run bridge
are the new steps that connect the order-reversing image bound to ambiguity.
Beyond, a research system operated by Nth Research Collective, assisted with discovery, proof development,
formalization, and manuscript preparation. The author accepts responsibility for the paper.

\end{document}